\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.045in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{18,70,92}
\usepackage[hidelinks]{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Joint limits of Gaussian divisor phases and an obstruction to simultaneous root covers},pdfauthor={Rui Hao}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}

\newcommand{\Z}{\mathbb Z}

\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\mathrm d}
\newcommand{\eps}{\varepsilon}

\allowdisplaybreaks[1]
\author{Rui Hao}
\date{}

\newcommand{\U}{\mathcal U}
\newcommand{\D}{\mathcal D}
\newcommand{\Hh}{\mathbb H}
\newcommand{\Hol}{\mathcal H}
\newcommand{\Nm}{\mathrm N}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\DeclareMathOperator{\wind}{wind}
\dedicatory{\upshape This is the thirty-second paper in the series \emph{Complex Geometry of Integers}.}
\title[Joint limits of Gaussian divisor phases]{Joint limits of Gaussian divisor phases and an obstruction to simultaneous root covers}
\begin{document}
\begin{abstract}
For a prime $Q$ we study the sums of $a^{it}$ over proper nontrivial
divisors of $Q^2+d^2$, with $d$ in a fixed finite set. Sampling $Q$
in any fixed reduced residue class gives a joint limit in the space
of holomorphic functions on the upper half-plane. On the half-strip
$\Re t>0$, $0<\Im t<1$, the support is a product. Each coordinate
can be any holomorphic function that omits $-1$, or the constant $-1$.
The prime factors in different coordinates are dependent. We prove
the support formula by approximating holomorphic functions by finite
subsums over distinct split primes. On a vertical line of Gaussian
integers the resulting simple zeros give a local surjection of winding
numbers onto a countable product of integer groups. No ordinary covering
can make all the corresponding roots single-valued.
\end{abstract}
\maketitle

\section{One prime and several divisor sums}
\noindent\textbf{Two independent sign changes for one prime.}
Take $Q=359$. The Gaussian integers $-1+\ii Q$ and $-2+\ii Q$
have norms
\[
 N_1=Q^2+1=2\cdot13\cdot4957,\qquad
 N_2=Q^2+4=5\cdot149\cdot173.
\]
Each norm has six divisors other than $1$ and $N_d$. For $d=1,2$ put
\[
 G_d(t)=\sum_{\substack{a\mid N_d\\1<a<N_d}}\ee^{\ii t u_{d,a}},
 \qquad u_{d,a}=\log a-\tfrac12\log N_d .
\]
Choose a square root of each $G_d$ at $t_*=1.075+0.25\ii$.
Two loops from $t_*$ allow us to change either sign while keeping
the other fixed.

Let $D_L,D_R$ be the discs of radius $0.06$ centred at
$0.78+0.25\ii$ and $1.37+0.25\ii$, respectively. Their zero counts
with multiplicity and the resulting square-root multipliers are
\[
\begin{array}{c@{\qquad}cc@{\qquad}cc}
\toprule
 & \multicolumn{2}{c}{\text{Zeros inside}} &
   \multicolumn{2}{c}{\text{Multipliers after one turn}}\\
\text{Disc} & G_1 & G_2 & \sqrt{G_1} & \sqrt{G_2}\\
\midrule
D_L &0&1&+1&-1\\
D_R &1&0&-1&+1\\
\bottomrule
\end{array}
\]
Both functions are nonzero on the two circles and on the horizontal
segment joining their nearest points. The interval bounds at the end
of the paper verify these facts and the zero counts. Follow the
segment from $t_*$ to either circle, go once counterclockwise and
retrace the segment. By the argument principle, the winding of
$G_d$ equals its zero count $w_d$ inside that circle. The square
root acquires the factor $(-1)^{w_d}$. The two loops, their
concatenation and the constant loop give all four sign pairs.

This example concerns the common nonzero set of two functions at
one prime. Theorem~\ref{cover} treats ratios at infinitely many
primes and constructs loops in every relative neighbourhood.

\subsection*{The divisor sums}

For $Q=11$ the two integers $Q^2+1$ and $Q^2+4$ are $2\cdot61$
and $5^3$. Their sums over divisors other than $1$ and the integer
itself are
\[
       2^{\ii t}+61^{\ii t},\qquad 5^{\ii t}+25^{\ii t}.
\]
For every $Q$ the two integers have greatest common divisor dividing
three. In particular a large prime which enters one product cannot
enter the other. We show that this restriction is compatible with
simultaneous approximation of functions of $t$.

Fix a nonempty finite set $\D$ of distinct positive integers and put
\begin{equation}\label{zd}
 N_d=Q^2+d^2,\qquad
 Z_{d,Q}(t)=\sum_{\substack{a\mid N_d\\1<a<N_d}}a^{\ii t}
   =\prod_{p^v\parallel N_d}\left(\sum_{j=0}^v p^{\ii jt}\right)
      -1-N_d^{\ii t}.
\end{equation}
All powers of positive numbers use real logarithms. In the opening
example $Z_{d,359}(t)=N_d^{\ii t/2}G_d(t)$. The exponential factor
has an entire logarithm, so it preserves zero counts and windings
along closed loops. Write
$\Hh=\{t:\Im t>0\}$, $\U=\{t:\Re t>0,\ 0<\Im t<1\}$ and
$\Hol(G)$ for the space of holomorphic functions on $G$ with its
compact-open topology. For $M\ge1$ and $(a_0,M)=1$, let
$\PP_T$ be uniform on the primes in $[T,2T]$ congruent to $a_0$
modulo $M$. In all limits the progression is fixed.

\begin{theorem}\label{joint}
As $T\to\infty$, the vector $(Z_{d,Q})_{d\in\D}$ converges in law in
$\Hol(\Hh)^{\D}$ to the random Euler products minus one in
\eqref{law}. The support of the law of their restrictions to $\U$ is
$\mathcal S^{\D}$, where
\[
 \mathcal S=\{f\in\Hol(\U):1+f\text{ is nowhere zero on }\U\}
                 \cup\{f\equiv-1\}.
\]
In particular, for $f_d\in\mathcal S$, compact $K\subset\U$ and
$\eps>0$,
\[
 \liminf_{T\to\infty}\PP_T
 \left(\max_{d\in\D}\|Z_{d,Q}-f_d\|_K<\eps\right)>0.
\]
One may also require a fixed proper prime divisor of each $N_d$,
chosen as in Lemma~\ref{progression}.
\end{theorem}
The domain matters. At $t=\ii y$ with $y>0$ every sum in \eqref{zd}
is nonnegative. At $\Im t>1$ it is bounded by $\zeta(\Im t)-1$.

\subsection{Gaussian phases}
Let $\mathcal O=\Z[\ii]$ and $\Nm J=|\mathcal O/J|$ for a nonzero ideal.
For $\alpha\ne0$ define the entire function
\begin{equation}\label{phase}
 B_{\alpha}(t)=
 \sum_{\substack{JL=(\alpha)\\J,L\ne\mathcal O}}
       \left(\frac{\Nm J}{\Nm L}\right)^{\ii t/2}.
\end{equation}
The pairs are ordered. For $Q>\max\D$ prime, $\alpha=-d+\ii Q$
has coprime coordinates. No inert prime divides $\alpha$, no two
conjugate split primes divide it together, and the exponent of the
ramified prime is at most one. Thus the norm bijects its ideal
divisors with the ordinary divisors of $N_d$. In particular,
\begin{equation}\label{identify}
       N_d^{\ii t/2}B_{-d+\ii Q}(t)= Z_{d,Q}(t).
\end{equation}
This normalization preserves the zeros and their multiplicities.
Interchanging $J,L$ shows that $B_\alpha$ is even and real on the
real axis.

Fix $h\ge1$. Let $\mathcal A$ consist of the points
$\alpha=-h+\ii Q$ for primes $Q>2h$, $Q\equiv3\pmod4$, for which
$Q^2+h^2$ and $Q^2+4h^2$ are composite. The centre and its left
neighbour $\alpha-h$ are composite in $\mathcal O$, while the right
neighbour $\alpha+h$ is a Gaussian prime. For all these centres
$B_\alpha(0)>0$. Put
\[
 \Sigma=\{t:|\Im t|<1\},\qquad
 \Omega=\Sigma\setminus\bigcup_{\alpha\in\mathcal A}B_\alpha^{-1}(0).
\]
The removed set is countable. Fix $\alpha_*\in\mathcal A$ and put
$R_\alpha=B_\alpha/B_{\alpha_*}$ on $\Omega$.

\begin{theorem}\label{cover}
For each $t_0\in\Omega$ and every relative neighbourhood $V$ of
$t_0$ in $\Omega$ there are distinct $\alpha_j\in\mathcal A$,
$j\ge1$, for which
\[
 [\gamma]\longmapsto
       \big(\wind(R_{\alpha_j}\circ\gamma,0)\big)_{j\ge1}
  \quad\text{maps }\pi_1(V,t_0)\text{ onto }\prod_{j\ge1}\Z .
\]
Every target has a rectifiable representative. For any fixed $n\ge2$
there is no surjective covering space of $\Omega$ on which all the
$R_\alpha$ have continuous $n$th roots. Both conclusions persist
after deleting any further countable set from $\Omega$, for base
points in the remaining space.
\end{theorem}

For a finite list the pullback of the coordinatewise power covering
of a complex torus always gives a simultaneous cover. In
\cite{wind}, the integer case admits a finite lattice description.
Here the obstruction occurs inside every neighbourhood. The selected
sequence may depend on the neighbourhood, and the assertion makes
no independence assumption about the full list of centres.

\subsection{Relation to value distribution}
Defant \cite[Theorem~3.1]{Defant} characterizes the complex exponents
$c$ for which the values of $\sigma_c(n)=\sum_{a\mid n}a^c$ are
dense in $\C$ as $n$ varies. Our variables are the linked quadratic
values of one prime, and approximation is locally uniform in the
exponent. Joint universality for translates of Dirichlet series
provides another setting for simultaneous approximation
\cite{Andersson}. Here a prime can be used in
at most one coordinate outside a finite exceptional set. Its use in
the proof of density gives a single term $\log(1+p^{\ii t})$ with
coefficient one. Section~\ref{subsec} proves the needed approximation
without choosing continuous phases.

\section{The limit law}\label{limit}
For every rational prime $p$ choose $U_p$ independently with
normalized Haar measure on the units of $\Z_p$ conditioned by
$U_p\equiv a_0\pmod{p^{v_p(M)}}$. Equivalently, its residues are
uniform on the compatible units at every finite level. Define
\[
 V_{p,d}=v_p(U_p^2+d^2),\qquad
 L_{p,v}(t)=\sum_{j=0}^v p^{\ii jt}.
\]
Infinite valuations have probability zero, since a nonzero quadratic
has finitely many roots in $\Z_p$ and the measures have no atoms.
Our joint limit is
\begin{equation}\label{law}
   Z_d(t)=\prod_p L_{p,V_{p,d}}(t)-1,\qquad d\in\D .
\end{equation}

Call $p$ exceptional if $p\le2|\D|+1$ or if it divides
$2M\prod_d d\prod_{d<e}(e^2-d^2)$. At a nonexceptional prime
$p\equiv3\pmod4$ all coordinates vanish in the valuation vector.
At a nonexceptional split prime $p\equiv1\pmod4$ at most one
coordinate is positive, and
\begin{equation}\label{local}
       \PP(V_{p,d}\ge j)=2/\varphi(p^j),\qquad j\ge1 .
\end{equation}
Indeed the two unit roots of $u^2=-d^2$ modulo $p$ lift uniquely at
each step, and the pairs for different $d$ are disjoint. In particular
both the all-zero pattern and every pattern with exactly one exponent
equal to one and the others zero have positive probability.

\begin{lemma}\label{progression}
There is a reduced subprogression of $a_0\bmod M$ on which every
original exceptional valuation has a prescribed finite value chosen
from a compatible joint pattern. For each $d$ one can also impose
$p_d\parallel N_d$ for distinct nonexceptional split primes $p_d$.
The subprogression has positive limiting relative density among
the sampled primes.
\end{lemma}
\begin{proof}
Choose a positive-probability vector of finite valuations at each
exceptional prime and fix a unit residue realizing it to one level
beyond the largest valuation, retaining the original modulus if
larger. At $p_d$ choose one of the two roots modulo $p_d$ and avoid
its unique root lift modulo $p_d^2$. The Chinese remainder theorem
and the prime number theorem in fixed progressions \cite{Dav} give
the claim. Each $p_d$ is a proper divisor for large $Q$.
For example, with $\D=\{1,2\}$ one may require $Q\equiv3\pmod4$,
$Q\equiv5\pmod{13^2}$ and $Q\equiv8\pmod{17^2}$. The last two
conditions give $13\parallel N_1$ and $17\parallel N_2$.
They may be combined with $Q\equiv1\pmod{3\cdot5^2}$ to freeze
the other exceptional odd primes.
\end{proof}

\begin{lemma}\label{tails}
The products in \eqref{law} converge locally uniformly almost surely
on $\Hh$ and are nowhere zero before subtracting one. Truncating the products gives weak convergence of \eqref{zd} to \eqref{law}.
\end{lemma}
\begin{proof}
For any fixed finite set of primes, the prime number theorem in
progressions gives convergence of the joint residues modulo all
fixed powers, with the above product law by the Chinese remainder
theorem. The finitely many possibilities $Q=p$ disappear. Exact
finite valuations are determined at finite levels, and the limiting
probabilities of their patterns sum to one.

Fix $\delta>0$ and let $Y$ exceed all exceptional primes. For
$Y<p\le\sqrt T$, divisibility of $N_d$ selects at most two reduced
classes modulo $Mp$. The Brun--Titchmarsh inequality \cite{MV}
bounds each count by $2T/(\varphi(Mp)\log(T/(Mp)))+O(1)$.
For large $T$, $\log(T/(Mp))\ge(\log T)/3$. Dividing by the
sample size gives $\PP_T(p\mid N_d)\ll_M1/(p-1)$. There are at
most five distinct prime factors larger than $\sqrt T$, since
$N_d\le5T^2$ for large $T$. Consequently
\begin{equation}\label{tail}
 \limsup_{T\to\infty}\EE_T\sum_{\substack{p>Y\\p\mid N_d}}p^{-\delta}
 \ll_M \sum_{p>Y}\frac{p^{-\delta}}{p-1}
 \ll_{\delta,M}Y^{-\delta}.
\end{equation}
Equation~\eqref{local} gives the corresponding estimate in the limit.

On $\Im t\ge\delta$ use
\[
 \log L_{p,v}=\log(1-p^{(v+1)\ii t})-\log(1-p^{\ii t})
\]
with the power-series branches. Its norm is bounded by
$C_\delta p^{-\delta}$ uniformly in $v\ge1$, and it is zero for
$v=0$. The expected sum of the tail norms in the limit tends to
zero. A countable exhaustion gives almost sure local uniform
convergence of the logarithms. For the sample the same tail tends
to zero in probability in the iterated limit by \eqref{tail}.
Thus the sums of logarithms converge in law. Explicitly, for a
compact exhaustion $(K_j)$ use the metric with terms
$2^{-j}\min(1,\max_d\|\cdot\|_{K_j})$. Discard its tail and compare
bounded Lipschitz test functions via the finite prime truncations
on the remaining compact sets. Exponentiation is continuous, and
$N_d^{\ii t}$ tends locally uniformly to zero. This proves the lemma.
\end{proof}

\section{Approximation by distinct split primes}\label{subsec}
Let $\mathcal P$ denote the primes $p\equiv1\pmod4$ with an arbitrary
finite set omitted. For $p\in\mathcal P$ put
\[
       g_p(t)=\log(1+p^{\ii t})
        =\sum_{\nu\ge1}\frac{(-1)^{\nu-1}}{\nu}p^{\ii\nu t}
        \quad(t\in\Hh).
\]
\begin{proposition}\label{sub}
The sums $\sum_{p\in F}g_p$ over finite subsets $F\subset\mathcal P$
are dense in $\Hol(\U)$.
\end{proposition}
We divide the proof into a separation argument and a rounding
argument. The latter works even on compact sets meeting $\Im t\le1/2$,
where the usual square-summability estimate for the individual
terms would be insufficient.

\begin{lemma}\label{functional}
If $\lambda$ is a nonzero continuous real-linear functional on
$\Hol(\U)$, then
\[ \sum_{p\in\mathcal P}\max(0,\lambda(g_p))=\infty. \]
\end{lemma}
\begin{proof}
Let $\ell(f)=\lambda(f)-\ii\lambda(\ii f)$ and
$\U^*=-\overline{\U}$. For a function on $\U\cup\U^*$ write
$f^\sharp(t)=\overline{f(-\overline t)}$. Define
\[
 T(f)=\tfrac12\left(\ell(f|_\U)+
                     \overline{\ell(f^\sharp|_\U)}\right).
\]
This continuous complex-linear functional is nonzero, since the
two domains are disjoint. Also $T(g_p)=\lambda(g_p)$.
There is a pair $K$ of disjoint mirror-image closed rectangles
inside these domains with $|T(f)|\le C_K\|f\|_K$. Extend the
functional to $C(K)$ by Hahn--Banach. Its Cauchy transform satisfies
\begin{equation}\label{cauchy}
 C(w)=T_t\big((w-t)^{-1}\big),\qquad
 T(f)=\frac1{2\pi\ii}\int_\Gamma C(w)f(w)\,\dd w ,
\end{equation}
where $w\notin K$ and $\Gamma$ consists of slightly larger positively
oriented rectangles. The second identity follows from Cauchy's
formula. The transform tends to zero at infinity and cannot extend
to an entire function, by Liouville's theorem and \eqref{cauchy}.

Let $a$ be the supremum of $u$ for which $C$ extends as a single
holomorphic function to
$(\C\setminus K)\cup\{w:\Im w<u\}$. The extensions agree by
uniqueness, and $a$ lies between the bottom and top heights of
$K$, so $0<a<1$. Some point $w_0$ of $K$ at height $a$ admits no
local continuation from below. Indeed, otherwise cover the two
horizontal sections by small discs centred at height $a$. On
overlaps the germs agree since the overlaps meet the lower
half-plane relative to this line. At both ends of each section
they agree with $C$ outside the rectangle by uniqueness.
If the line is the upper edge, agreement above the edge then
propagates through the overlapping discs from the ends.
Compactness would extend the domain past height $a$.
In particular $\Re w_0\ne0$.

For $0<b<a$ sufficiently close to $a$, move the bottom edges of
$\Gamma$ to height $b$, keeping its sides and top outside $K$.
The deformation takes place in the extended domain of $C$.
Uniformly on the new contour,
\[
 A_p:=\lambda(g_p)=T_t(p^{\ii t})+O_b(p^{-2b})=O_b(p^{-b}).
\]
Consider the Dirichlet series
\[
 D(s)=\sum_{p\in\mathcal P}A_p(\log p)p^{-s},\qquad
 H(z)=\sum_{p\in\mathcal P}(\log p)p^{-z}.
\]
The first is absolutely convergent for $\Re s>1-a$. We have
$H(z)=1/(2(z-1))+H_0(z)$ with $H_0$ holomorphic across every bounded
part of the line $\Re z=1$. Indeed, subtract
$-\tfrac12(\zeta'/\zeta+L'/L(\,\cdot\,,\chi_4))$, where $\chi_4$
is the nonprincipal character modulo four. The difference consists
of omitted primes, the factor at two and prime powers of exponent
at least two, holomorphic for $\Re z>1/2$. The two functions
$\zeta,L(\,\cdot\,,\chi_4)$ have no zeros on $\Re z=1$
\cite{Dav}.

For $\Re s>1-b$, summing under the integral gives
\begin{align}
 D(s)&=\frac1{2\pi\ii}\int_\Gamma C(w)H(s-\ii w)\,\dd w+R(s)
 \notag\\
 &=\frac1{2\ii}C\left(\frac{s-1}{\ii}\right)+R_1(s).
 \label{transfer}
\end{align}
Here $R$ is holomorphic for $\Re s>1-2b$. The pole term in
\eqref{transfer} follows by applying \eqref{cauchy} to
$(s-1-\ii t)^{-1}$ initially for $\Re s>1$ and continuing.
To justify the domain for $R_1$, fix a bounded open interval of
imaginary parts containing $0$ and $\Re w_0$. The possible imaginary
parts of $s-\ii w$ stay bounded. Thus $H_0$ is regular in the
required range down to $\Re z=1-\eta$ for some $\eta>0$.
Choose $b>a/2$ with $a-b<\eta/2$. Then the integral involving
$H_0$, and hence $R_1$, continues across the relevant segment of
$\Re s=1-a$. It follows that $D$ is regular at $1-a$ and has a
singularity at $1+\ii w_0$.

If the sum of the positive parts of $A_p$ were finite, the positive
part of $D$ would be holomorphic on $\Re s>0$. The series with
coefficients $\max(0,-A_p)\log p$ would have abscissa of convergence
$1-a$, by the nonreal singularity, yet be regular at the real
point $1-a$. This contradicts Landau's theorem for nonnegative
coefficients. In fact a Taylor expansion about a real point just to
the right would then reach a point to the left of the abscissa.
All terms after expansion in the leftward displacement are
nonnegative, so interchanging the sums would give convergence
there.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{sub}]
The lemma and real Hahn--Banach separation show that the convex hull
of the finite subsums of any tail is dense. Its elements are precisely
the finite sums $\sum c_pg_p$ with $0\le c_p\le1$.
Fix a compact $K\subset\U$ on which $\Im t\ge\delta>0$.
In the block $n\le\log p<n+1$ write $u_p=\log p-n$. For large $n$,
\[
          h_n(u,t)=\log(1+\exp(\ii t(n+u)))
\]
is analytic for $|u|\le4$ and bounded there by
$O_K(\ee^{-\delta n})$ uniformly on $K$. Its Taylor polynomial in
$u$ through degree $2n$ has error
$O_K(\ee^{-\delta n}4^{-2n})$ on $0\le u\le1$.

In each occupied block preserve the real moments
$\sum_p c_p u_p^j$ for $0\le j\le2n$. If more than $2n+1$
coefficients are strictly fractional, their moment columns are
linearly dependent. Move the coefficients along a nonzero real
dependence to the first endpoint of the cube. Repeat until at most
$2n+1$ remain fractional and round those to endpoints. The moment
preserving moves together cost at most twice the number of primes
times the Taylor error, by comparing the initial and final sums.
Rounding costs $O_K((2n+1)\ee^{-\delta n})$.
For a tail beginning at $\log p\ge n_0$ the total error is at most
\[
 C_K\sum_{n\ge n_0}\ee^{-\delta n}
                \big(\ee^{n+1}4^{-2n}+2n+1\big).
\]
Choose $n_0$ first, then a convex approximation on this tail.
The bound tends to zero independently of the size of the
finite sum. Taking unions of finitely many compact sets proves
the proposition.
\end{proof}

\section{Joint support and zero counts}
\begin{proof}[Proof of Theorem~\ref{joint}]
Lemma~\ref{tails} gives convergence. By Hurwitz's theorem, a limit
on $\U$ of functions omitting $-1$ either omits $-1$ or is identically
$-1$. This proves the support inclusion.

Fix the exceptional valuation vectors and the extra first powers
as in Lemma~\ref{progression}, and denote their finite products by
$A_d(t)$. These are zero-free on $\Hh$. For disjoint finite sets
$F_d$ of the remaining split primes the vector
\begin{equation}\label{finite}
       \left(A_d(t)\prod_{p\in F_d}(1+p^{\ii t})-1\right)_{d\in\D}
\end{equation}
belongs to the support. Choose a cutoff above the chosen
primes, prescribe the desired valuations up to it and require zero
for all unused primes below it. This finite event has positive
probability by \eqref{local}. By independence and the tail bound,
the remaining product lies as near one as required on the given
compact sets with positive conditional probability once the cutoff
is large.

If $1+f_d$ never vanishes on $\U$, then $(1+f_d)/A_d$ has a
holomorphic logarithm there by simple connectivity.
Apply Proposition~\ref{sub} successively to these logarithms,
discarding all previously chosen primes at each step.
Exponentiating gives simultaneous approximation by \eqref{finite}.
For a coordinate equal to $-1$ first approximate it by the constants
$-1+\ee^{-j}$. This proves equality of the supports.
The lower bound for open sets under weak convergence gives the
liminf assertion. The argument applies also in the subprogression
of Lemma~\ref{progression}, which has positive relative density.
\end{proof}

\begin{corollary}\label{zeros}
In finitely many disjoint closed discs contained in $\U$ prescribe
a nonnegative integer for each disc and each $d$. With positive
lower relative density in the sense of Theorem~\ref{joint}, the
functions $B_{-d+\ii Q}$ simultaneously have the prescribed numbers
of zeros, counted with multiplicity, in the interiors, and none on
the boundary circles.
\end{corollary}
\begin{proof}
For each $d$ take a polynomial $P_d$ with one factor per requested
zero centred at the respective disc centre, using $P_d=1$ for an
empty list. Choose $c_d\ne0$ small enough that $|c_dP_d|<2\pi$
on all the discs. The function $\exp(c_dP_d)-1$ lies in
$\mathcal S$ and has exactly the required counts. Apply
Theorem~\ref{joint}, Rouch\'e's theorem on the boundary circles
and \eqref{identify}. A count of one ensures simplicity.
A higher count permits splitting.
\end{proof}

For a holomorphic function $f$ on $\Hh$ let $\mu_f$ be the counting
measure of its zeros with multiplicities, with the convention
$\mu_0=0$ for the identically zero function only.

\begin{proposition}\label{jensen}
The vectors $(\mu_{Z_{d,Q}})_d$ converge in distribution in the
vague topology to $(\mu_{Z_d})_d$. In a subprogression as in
Lemma~\ref{progression} the expectations converge as well when tested
against continuous compactly supported functions on $\Hh$, with the
limit law taken for that subprogression.
\end{proposition}
\begin{proof}
For each $d$ the probabilities $2/(p-1)$ over nonexceptional split
primes have divergent sum by the prime number theorem in progressions.
Independence across $p$ gives infinitely many hits almost surely,
so $Z_d(\ii)>0$. The map $f\mapsto\mu_f$ is continuous at every
function not identically zero. Indeed, isolate the finitely many
zeros near a test function's support by small disjoint circles.
Uniform convergence keeps the complement zero-free on the compact
set and preserves the counts inside the circles. Shrinking the
circles proves the assertion by continuity of the test function.
The continuous mapping theorem now applies.

For expectations, take a fixed divisor $p_d$ from the lemma. Cover
the support of the test function by the interior of a circle centred
at $\ii H$ of radius $r<H$. Such a circle exists for large $H$,
since $|t-\ii H|^2-H^2=|t|^2-2H\Im t$. Choose $r<R<H$ and
put $\delta=H-R$. At $\ii H$, both the sampled function for large
$Q$ and its limit are at least $p_d^{-H}$ by positivity.
On the outer circle the logarithm of the maximum modulus is at most
$C_\delta(1+\sum_{p\mid N_d}p^{-\delta})$ by the product bounds.
In the limit use $V_{p,d}>0$ in the sum. Jensen's formula bounds the
inner zero count by a constant times this last majorant, with a
constant also depending on $p_d,H,r,R$. Finite heads are bounded
and the expected tails are arbitrarily small by \eqref{tail}.
This gives uniform integrability along every sequence $T\to\infty$
and proves convergence of the expectations.
\end{proof}

\section{From simple zeros to a covering obstruction}
Take $\D=\{h,2h\}$ and $a_0=3$, $M=4$. Lemma~\ref{progression}
ensures both compositeness conditions defining $\mathcal A$.
Every open disc in $\Sigma$ contains a smaller disc avoiding the
axes. By the symmetries of \eqref{phase} this smaller disc can be
reflected into $\U$. Corollary~\ref{zeros} therefore gives a simple
zero of some $B_\alpha$ in the original disc. In fact a positive
lower proportion of the primes in this progression work for each
fixed disc.

\subsection{A second proof of the simple-zero assertion}
This step can also be obtained directly from the local laws, without
Proposition~\ref{sub}. Work in the subprogression just chosen.
Write $A=A_h$ in \eqref{finite}. Given $t_0=x+\ii y\in\U$, choose
$w\ne0$ with $A(t_0)\ee^w=1$. Choose $X\to\infty$ along
$X^{\ii x}=w/|w|$. For each $j$ choose $X=X_j$ sufficiently large
that $[X,(1+1/j)X]$ contains $\lfloor |w|X^y\rfloor$ available
split primes. This uses the prime number theorem for each fixed $j$
and $y<1$. Denote a set of exactly that size by $F_j$.

For $t=t_0+z/\log X$, uniformly on compact sets of $z$,
$p^{\ii t}=X^{\ii t_0}(\ee^{\ii z}+o(1))$ on this block. The
quadratic errors in the logarithms sum to $O(X^{-y})$. Therefore
\[
 A(t)\prod_{p\in F_j}(1+p^{\ii t})-1
       \longrightarrow A(t_0)\exp(w\ee^{\ii z})-1 .
\]
The limit has a simple zero at $z=0$. On a small fixed circle
about zero the zero count is stable. Fix one sufficiently large
block, so the corresponding $t$-disc lies in the desired neighbourhood.
The finite-pattern and tail argument for \eqref{finite} gives
positive probability to every sufficiently small perturbation
neighbourhood of this product. Lemma~\ref{tails} and the open-set
bound now give the asserted lower density.

\begin{proof}[Proof of Theorem~\ref{cover}]
Include any further deletions in a single countable set $E$ with
$\Sigma\setminus E$ the space under consideration. Choose a disc
about $t_0$ whose complement of $E$ lies in $V$, in which the
reference has no zeros. Inductively choose nested smaller discs
$D_j$ centred at $t_0$ of radius less than $2^{-j}$, free of zeros
of the reference and of all previously chosen phases.
In $D_j$ choose a simple zero $z_j$ of a new $B_{\alpha_j}$.
This fixes the entire sequence before any target is prescribed.

Given $(m_j)_{j\ge1}\in\prod_{j\ge1}\Z$, suppose the first $j-1$
loops have been traversed. Subtract their contribution to the
$j$th winding from $m_j$ and denote the result by $k_j$.
Use a circle about $z_j$ in $D_j$ of radius less than
$2^{-j}/(1+|k_j|)$ enclosing no other zero of $B_{\alpha_j}$.
Its circumference can avoid $E$ since only countably many radii
are forbidden. Join $t_0$ to the circle by two segments in
$D_j\setminus E$ and return by the reverse path. For the intermediate
point one need only avoid countably many lines. Traversing the
circle $k_j$ times with sign contributes precisely $k_j$ to the
$j$th winding and zero to earlier ones.

These loops have summable lengths and shrinking diameters.
Concatenating on successive intervals of lengths $2^{-j}$ and
setting the endpoint to $t_0$ gives a rectifiable loop.
For each fixed coordinate the entire later tail stays in a disc
where its ratio has a logarithm. Its final winding is therefore
$m_j$. If a simultaneous covering existed, a sheet over an evenly
covered neighbourhood of $t_0$ would give continuous roots there.
Every winding in that neighbourhood would be divisible by $n$,
contradicting the surjection.
\end{proof}

\section*{Interval bounds for the opening example}
By \eqref{identify}, the function denoted by $B$ in the interval log
is $G_d=B_{-d+359\ii}$ for each $d$. Write $u_a=u_{d,a}$ for a fixed $d$. On $|z|=r$ the exponential
series gives
\[
 |G_d(c+z)-G_d(c)-G'_d(c)z|
 \le E=\sum_a \ee^{-u_a\Im c}
       \bigl(\ee^{r|u_a|}-1-r|u_a|\bigr).
\]
Put $C=|G_d(c)|$ and $L=r|G'_d(c)|$. If $C-L-E>0$, comparison
with the constant term excludes zeros by Rouch\'e's theorem.
If $L-C-E>0$, comparison with $G'_d(c)z$ gives one simple zero.
At the two centres with $r=0.06$, interval evaluation gives
\[
\begin{array}{c@{\qquad}cc}
\toprule
 &D_L&D_R\\
\midrule
G_1 & C-L-E>4.4649 & L-C-E>0.1464\\
G_2 & L-C-E>0.3907 & C-L-E>4.0439\\
\bottomrule
\end{array}
\]
Divide the segment $[0.84,1.31]+\ii/4$ into $47$ equal parts.
On each part with midpoint $m$, the derivative bound gives
\[
 |G_d(t)|\ge |G_d(m)|-\tfrac1{200}\sum_a |u_a|\ee^{-u_a/4}.
\]
These lower bounds exceed $0.3546$ for $G_1$ and $0.6162$ for $G_2$.

\smallskip
\noindent\textbf{Reproduction.}
Run \texttt{python3 anc/check\_359.py} with assertions enabled.
The script uses \texttt{mpmath} 1.3.0 interval arithmetic at 36 decimal
digits and also isolates each simple zero to within $10^{-6}$.
The output is in \texttt{anc/check\_359.txt}.
The separate standard-library script \texttt{anc/check.py} verifies
the divisor identity on 187 pairs, counts unit residues at split
primes and constructs a progression with prescribed prime factors.
Its output is in \texttt{anc/check.txt}. The limit and covering
theorems are independent of the numerical checks.

\section*{Author contributions, AI assistance and review}
Rui Hao directed the research on Gaussian divisor phases in the series Complex Geometry of Integers. He selected the two sign changes at the prime 359 as the opening example and requested interval verification of the zero counts.

OpenAI's ChatGPT and Codex assisted with the mathematical arguments, proof checks, the construction of the example, the verification programs and the preparation of the English manuscript. AI tools generated most of the text.

Rui Hao has reviewed and understood parts of this work, including the main results, without independently checking every proof. He has authorized public posting of this version. The internal checks do not constitute external peer review.

\smallskip
\noindent\textit{Rights notice.} No permission is granted to use this manuscript for training or fine-tuning AI models without the rights holder's express written consent.

\end{document}